\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=24mm,bottom=25mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\usepackage{hyperref}
\definecolor{ink}{rgb}{0.08,0.22,0.34}
\definecolor{teal}{rgb}{0.02,0.39,0.40}
\hypersetup{colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
pdftitle={Sharp periodicity in the vector subtraction games T(2, 4m+1)},
pdfauthor={Nikita Miropolskiy}}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\DeclareMathOperator{\mex}{mex}
\newcommand{\code}[1]{{\small\ttfamily #1}}
\newcommand{\gap}{\mathcal E}
\newcommand{\sA}{\mathsf A}
\newcommand{\sB}{\mathsf B}
\newcommand{\proofid}{\detokenize{eea776dff007a28483fd26908f7313b64b4907a3}}
\newcommand{\tight}{\setlength{\abovedisplayskip}{7pt}\setlength{\belowdisplayskip}{7pt}}
\begin{document}
\tight
\thispagestyle{plain}
\begin{center}
{\color{ink}\LARGE\bfseries Sharp periodicity in the vector subtraction\\[4pt]
games \(T(2,4m+1)\)\par}
\vspace{11pt}
{\large \href{https://orcid.org/0009-0002-7493-5514}{Nikita Miropolskiy}}\\[4pt]
27 December 2026
\end{center}
\begin{abstract}
For every \(m\ge1\) we prove two translation identities for the full
Sprague--Grundy function of \(T(2,4m+1)\). This settles the case \(a=2\)
of Chakrawar's Conjecture~3. The diagonal identity starts one whole
period earlier than conjectured. We give uniform counterexamples to
lowering either threshold any further. The proof compares different
games by inserting two places into a gap between four marks. Induction
reduces the infinite family to 24 finite windows and one comparison
between sizes 49 and 51. Lean checks the proof, including the finite
calculations, by kernel reduction.
\end{abstract}

\section{Two sharp thresholds}
Write \(\N=\{0,1,\ldots\}\). In \(T(2,b)\) a move from \(P=(x,y)\in\N^2\)
subtracts one of \(u=(2,b)\), \(v=(b,2)\), \(u+v=(b+2,b+2)\), provided the
result stays in \(\N^2\). The value \(G(P)\) is the least nonnegative integer
missing from the values of its legal options. The sum of the coordinates
decreases, so this defines a unique function. There are at most three
options, hence \(G(P)\in\{0,1,2,3\}\).

For an integer \(m\ge1\) put \(L=2m+1\), \(b=4m+1=2L-1\), and set
\[
\begin{aligned}
 w&=2L u+2v=(p,r), & p&=4b+2, & r&=b(b+1)+4,\\
 Q&=(q,q), & q&=p+r=(b+2)(b+3), & W&=r-p=(b-1)(b-2).
\end{aligned}
\]

\begin{thm}\label{main}
For every \(m\ge1\) and every \(P=(x,y)\in\N^2\),
\begin{align}
 G(P+w)&=G(P) &&\text{if } y-x\ge2, \tag{A}\label{a}\\
 G(P+Q)&=G(P) &&\text{if } x\ge p,\quad 0\le y-x<W+2. \tag{B}\label{b}
\end{align}
For \(D,X_0\in\N\), \eqref{a} holds throughout \(y-x\ge D\) exactly when
\(D\ge2\), and \eqref{b} holds throughout \(x\ge X_0,\ 0\le y-x<W+2\)
exactly when \(X_0\ge p\).
\end{thm}

The sharpness assertions fix the two vectors and the width in \eqref{b}.
We do not address the shortest possible vectors. In fact, for
\(z=L(b+2)+b-1\), the failures just outside the stated domains are
\begin{equation}\label{fail}
\begin{aligned}
 G(z,z+1)&=1, & G((z,z+1)+w)&=3,\\
 G(p-1,r)&=2, & G((p-1,r)+Q)&=3.
\end{aligned}
\end{equation}
For example, \(b=5\) gives \(w=(22,34)\) and \(q=56\). The first failure
is at \((25,26)\), the second at \((21,34)\).

\newpage
\section{From the whole quadrant to three strips}
Larsson, Saha and Yokoo~\cite{LSY} studied outcome patterns in vector
subtraction games. Here the identities distinguish all four nim-values.
Chakrawar~\cite{C} gives a finite reduction for this purpose. In his
Conjecture~3, taking \(a=2\) forces \(4m<b<4m+2\), hence \(b=4m+1\).
His vector \(2(b-ma)u+av\) becomes \(w\), and his margin
\(a((2m+1)a-b)\) becomes 2. His diagonal bound is \(p+q\).
Theorem~16 of~\cite{C} already gives the bounds \(2,p\) for
\(m=1,2,3\). Proposition~17 verifies the conjectured bounds through
\(m=10\) by computation. Theorem~20 treats \(4m-1\), leaving the \(4m+1\) family open
in Section~6.5 of that version.

For \(P=(x,y)\) put \(d(P)=y-x\), \(h=b+2\), \(s=b-2\).
We give the reduction explicitly to show where the improved threshold
enters. Write \(\sA(P)\) and \(\sB(P)\) for the equalities in
\eqref{a} and \eqref{b}, respectively.

\begin{lem}[Specialization of {\cite[Theorem 12]{C}}]\label{strips}
It suffices to prove the following three statements.
\[
\begin{array}{rlll}
 1.&\sA(P)&0\le x<h,& 2\le d(P),\\
 2.&\sA(P)&h\le x<p+q+h,&2\le d(P)<2+s,\\
 3.&\sB(P)&p\le x<2p+b,&0\le d(P)<W+2.
\end{array}
\]
\end{lem}
\begin{proof}
Induct simultaneously on the coordinate sum at the translated point,
\(P+w\) or \(P+Q\). Symmetry of the moves gives \(G(x,y)=G(y,x)\), so
we can use the diagonal identity in either orientation.

For \(\sA(P)\) suppose \(x\ge h\). All three moves are legal. If
\(d(P)\ge2+s\), each option has difference at least 2 and the induction
hypothesis identifies the corresponding option values. Otherwise we
may assume \(x\ge p+q+h\). Put \(P_0=P-Q\). By induction
\(G(P)=G(P_0)=G(P_0+w)\). Compare the options of \(P_0+w\) and \(P+w\).
After subtracting \(u\) the difference lies in \([W+2-s,W+2)\), so use
\(\sB\). For \(t=v\) or \(u+v\), let \(R=P_0-t\). Its first coordinate
is at least \(p\), and \(2\le d(R)<2+2s\le W+2\). Thus
\[
 G(R+w)=G(R)=G(R+Q)=G(R+Q+w)
\]
by \(\sA,\sB,\sA\) at smaller sums. This proves equality of the two mex values.

For \(\sB(P)\) suppose \(x\ge2p+b\). After subtracting \(u\) or \(u+v\)
both coordinates are at least \(p\), and the absolute difference is
less than \(W+2\). Apply \(\sB\) by induction. Do the same for \(R=P-v\)
if \(d(R)<W+2\). Otherwise \(S=R-w\) has first coordinate at least \(p\)
and \(2\le d(S)<2+s\). Now
\(G(R+Q)=G(S+Q)=G(S)=G(R)\), again by \(\sA,\sB,\sA\) at smaller
sums. The three option values agree, as required.
\end{proof}

\newpage
\section{A square in move coordinates}
Every point has a representation
\begin{equation}\label{loc}
 P=(X,Y)+iu+jv=(X+2i+bj,Y+bi+2j),\quad 0\le X,Y<b,\quad i,j\in\Z .
\end{equation}
Indeed, divide \(y-x=sk+t\) and \(x-2k=hj+z_0\) with
\(0\le t<s\), \(0\le z_0<h\). First try
\((X,Y;i,j)=(z_0,z_0+t;j+k,j)\). If \(z_0+t\ge b\), subtract \(u\)
from the offset and increase \(i\) by one. Since then \(3\le z_0\le b+1\),
both new offsets are in range. Uniqueness is unnecessary.

Let \(F_L(X,Y;i,j)\) equal \(G(P)\) for a legal point and 4 otherwise.
Suppress the fixed offsets. At a legal point the recurrence is
\[
 F_L(i,j)=\mex\{F_L(i-1,j),F_L(i,j-1),F_L(i-1,j-1)\}.
\]
The marker 4 cannot affect this mex. Put
\(M=\max(6L-1,4L+9)\) and \(T=2L+2\). Use the square
\(-10\le i,j\le M\). Its lower and left edges are outside the
quadrant since \(b-1+2M-10b<0\).

\begin{lem}\label{window}
For each offset pair require the following identities when both index
pairs belong to the square and the starting point is legal.
\begin{align}
 F_L(i+2L,j+2)&=F_L(i,j) &&\text{if }d(P)\ge2,\tag{\(\sA_L\)}\label{wa}\\
 F_L(i+T,j+T)&=F_L(i,j) &&\text{if } i,j\ge2,\quad |i-j|<2L.\tag{\(\sB_L\)}\label{wb}
\end{align}
Together these imply \eqref{a} and \eqref{b} for this game.
\end{lem}
\begin{proof}
The shifts are \(w\) and \(Q\) in \eqref{loc}. Write \(k=i-j\), so
\(d(P)=Y-X+sk\) and \(x=X+hj+2k\). We check the three strips in order.

\emph{First strip.} It suffices to take \(y\le3Lb\). For fixed \(x\),
the value is constant when \(2y\ge bx\), by induction on \(x\) since
each subtraction preserves this inequality. At \(y=3Lb\) the bound
holds on both sides of \eqref{a}, as \(x\le2L\), \(x+p\le10L\) and
\(r=2Lb+4\). Here \(d(P)\ge2\) implies \(k\ge0\), so \(j\le0\). Also
\[
 i=\frac{b(y-Y)-2(x-X)}{b^2-4}
 \le 3L+\frac{12L+2b-2}{b^2-4}\le3L+3.
\]
Hence \(i+2L\le5L+3\le M\). Legality excludes indices below the square.

\emph{Second strip.} We have \(0\le k\le2\) by \(|Y-X|\le b-1\).
As \(q=Th\) and \(p<4h\), we get \(j\le T+4\), so \(i+2L\le4L+8\).

\emph{Third strip.} The difference bounds give \(-1\le k\le2L-1\).
If \(j\le1\), then \(i\le2L\) and \(x\le4b+1<p\). If \(i\le1\), then
\(j\le2\) and \(x\le3b+1<p\). Finally \(hj-2\le x<9b+4\) gives
\(j\le8\), so \(\max(i,j)+T\le4L+9\). Apply Lemma~\ref{strips}.
\end{proof}
\newpage
\section{Inserting two places}
For \(L\ge49\), the square ends at \(6L-1\). We can therefore describe
every nonnegative index by a block number in \(\{0,\ldots,5\}\) and a
residue. The key observation is that the two offsets also give positions
on the same scale. Write
\[
 X=2(L-A)+e,\qquad Y=2(L-B)+f,\qquad e,f\in\{0,1\}.
\]
Then \(1\le A,B\le L\), with \(e=0\) if \(A=1\) and \(f=0\) if \(B=1\).
For \(i\ge0\) write \(i=k_i L+\rho(i)\), where \(0\le\rho(i)<L\).
For \(i<0\) keep the signed index itself and put \(\rho(i)=0\).
Use the same convention for \(j\).

\paragraph{The rule.}
The four marks of a record \(S=(X,Y;i,j)\) are
\(A,B,\rho(i),\rho(j)\). An integral interval \([c,c+g]\subseteq [0,L]\)
is \emph{free} if its open interior contains no mark. Insertion at \(c\)
changes \(L\) to \(L+2\) and each mark \(t\) to
\[
 U_c(t)=
 \begin{cases} t& t\le c,\\ t+2&t>c.\end{cases}
\]
It keeps the bits, block numbers and negative indices. Reconstructing
the record gives \(S^+\) in the larger square. Thus \(X\) increases by 4
if \(A\le c\) and stays fixed otherwise. A nonnegative \(i\) increases
by \(2k_i+2\mathbf{1}_{\rho(i)>c}\).

\begin{center}
\setlength{\unitlength}{1pt}
\begin{picture}(373,74)
\put(0,52){\makebox(43,10)[l]{\(L=49\)}}
\put(0,16){\makebox(43,10)[l]{\(L=51\)}}
\put(56,56){\line(1,0){294}}
\put(56,20){\line(1,0){306}}
{\color{teal}\linethickness{2pt}
\put(152,56){\line(1,0){102}}\put(152,20){\line(1,0){114}}}
\multiput(56,56)(0,-36){2}{\circle*{4}}
\multiput(98,56)(0,-36){2}{\circle*{4}}
\multiput(152,56)(0,-36){2}{\circle*{5}}
\multiput(254,56)(12,-36){2}{\circle*{5}}
\multiput(308,56)(12,-36){2}{\circle*{4}}
\multiput(350,56)(12,-36){2}{\circle*{4}}
\small
\put(56,66){\makebox(0,0){0}}\put(98,66){\makebox(0,0){7}}
\put(152,66){\makebox(0,0){16}}\put(254,66){\makebox(0,0){33}}
\put(308,66){\makebox(0,0){42}}\put(350,66){\makebox(0,0){49}}
\put(56,9){\makebox(0,0){0}}\put(98,9){\makebox(0,0){7}}
\put(152,9){\makebox(0,0){16}}\put(266,9){\makebox(0,0){35}}
\put(320,9){\makebox(0,0){44}}\put(362,9){\makebox(0,0){51}}
\put(207,38){\makebox(0,0){\color{teal}\(17\longrightarrow19\)}}
\end{picture}

{\small Insertion at \(c=16\). Only the gap from 16 to 33 grows.}
\end{center}

\paragraph{Small distances.}
Include the endpoints \(0,L\) among the marks. For any two such marks
\(t,z'\) and integer \(\lambda\), the expression
\(R=\lambda L+t-z'\) either stays fixed or has \(|R|\ge7\) before a
length-seven insertion and moves farther from zero. For \(\lambda=0\)
only marks on opposite sides can change their distance. For
\(\lambda=1\) write \(R=t+(L-z')\). Both terms are unchanged if \(t\)
is on the left and \(z'\) on the right. Otherwise at least one term
is at least 7 and neither decreases. For \(\lambda\ge2\) use \(R\ge L\).
Negative \(\lambda\) follow by negating and exchanging marks.

\paragraph{Legality.}
Two nonnegative indices always give a legal point. Two negative ones
never do. Suppose \(j=-n<0\) and \(i\ge0\). If \(i=0\) then \(x<0\).
If \(i>0\) we have \(y>0\), since \(b\ge97\) and \(n\le10\). Now
\[
 x=2\big((k_i+1-n)L+\rho(i)-A\big)+n+e.
\]
The distance observation preserves its sign test since \(n+e\le11<14\).
Exchanging the axes covers the last case.

\newpage
\section{Why one comparison of sizes suffices}
Let \(\gap_L\) denote the statement that for every record in the
square and every free interval \([c,c+7]\),
\[
                         F_L(S)=F_{L+2}(S^+).
\]
The equality includes the outside marker. The length is a lower bound
on the available space. Any longer free interval with the same left
endpoint gives the same insertion.

\begin{thm}[Insertion]\label{ins}
For every odd \(L\ge49\), \(\gap_L\) holds.
\end{thm}
\begin{proof}
Section~\ref{finite} supplies \(\gap_{49}\). For odd \(L\ge51\) assume
\(\gap_{L-2}\). Inside this induction, use strong induction on
\(N=i^++j^++20\) in the \emph{larger} square, simultaneously for all
offsets and cuts. By legality it suffices to consider legal records.

\emph{Free length at least eight.}
Reduce either index or both by one. The lower edges are illegal, so
the predecessor records are still in the square. Each has a free
interval \([c,c+7]\). Indeed, a positive residue on the right decreases
to at least \(c+7\), and a positive residue on the left stays on the
left. At a block boundary, residue zero becomes \(L-1\) in the preceding
block. It lifts to \(L+1\) in that block, the correct predecessor for
block length \(L+2\). The step from index 0 to \(-1\) and steps between
negative indices also commute with insertion.

Thus the lifted predecessors are exactly the three predecessors of
\(S^+\). Each has smaller \(N\). Their three values agree by the inner
induction, including illegal options, so the mex values agree.

\emph{Free length seven.}
Let \(I=[c,c+7]\). Among the five intervals \([10a,10a+10]\) for
\(a=0,\ldots,4\) there is a free one \(J=[d,d+10]\), since the interiors
are disjoint and there are only four marks. If the interiors of \(I\)
and \(J\) overlap, they separate the marks in the same way. Insertion
in \(J\) gives the desired record by the preceding case.

Otherwise shorten \(J\) by two, decreasing the marks on its right by
two and changing \(L\) to \(L-2\). This gives a valid record \(S_0\).
The shortened interval has length eight. The interval \(I\) still has
length seven, with left endpoint \(c'=c-2\) if \(J\) precedes \(I\)
and \(c'=c\) otherwise. Insert at \(c'\) in \(S_0\) to obtain \(S_1\).
The outer induction applied twice gives
\[
               F_L(S)=F_{L-2}(S_0)=F_L(S_1).
\]
Restoring \(J\) in \(S_1\) gives \(S^+\), since each operation simply
moves the marks to the right of its own cut. This last insertion has
free length eight and the very same target rank \(N\). The first case
at this rank therefore applies to \(S_1\), completing both inductions.
\end{proof}

\paragraph{The length cannot be reduced to six.}
At \(L=49\), \(S=(96,96;7,252)\) has marks \(1,1,7,7\). The interval
\([1,7]\) is free, yet the certified values are
\(F_{49}(96,96;7,252)=3\) and \(F_{51}(100,100;9,264)=2\).
Thus length seven is sharp for this insertion rule.

\newpage
\section{Transport of periods and boundary values}
\begin{prop}\label{transport}
The two window identities hold for every odd \(L\ge3\).
\end{prop}
\begin{proof}
Section~\ref{finite} treats \(3,5,\ldots,49\). Suppose \(L\ge51\) is odd
and the result holds for \(L-2\). In the starting record at size \(L\),
choose a free interval \([d,d+11]\) among the five with
\(d=0,10,20,30,40\). Their \emph{integer} interiors are disjoint.
Set \(c=d+2\). The two places reserved on the left allow a residue
to advance by two without crossing the cut.

Indeed, in \eqref{wa} we have \(i\ge j\) and \(i\ge0\) by legality.
Adding \(2L\) to \(i\) leaves its residue unchanged. The other changes
in \eqref{wa} and \eqref{wb} add 2 or \(2L+2\). Their residues either
advance by two or wrap to 0 or 1. Crossing from a negative index to a
nonnegative one by adding 2 also gives 0 or 1. Hence \([c,c+9]\) is
free in both records.

Shorten this interval by two in each record. This preserves the
offset restrictions and the block numbers, so the records fit the
smaller square. Both recover by insertion at \(c\) in a free interval
of length seven. By Theorem~\ref{ins} both values are preserved.
The shifts become precisely the smaller shifts. Two full blocks now
contribute \(2(L-2)\). For a residue \(t\) on the right, wrapping is
governed by the equivalent tests \(t+2\ge L\) and
\((t-2)+2\ge L-2\). A residue on the left starts at most at \(c-2\)
and stays at most \(c\).

It remains to check the conditions in the smaller square.
For \eqref{wb}, the lower bounds of 2 persist since \(c\ge2\), and
the comparison with two full blocks follows from the distance
observation of Section~4 applied to the inverse insertion.
For \eqref{wa}, let \(k=i-j\). The comparisons of \(k\) with 0 and 1
persist by the same observation. If one index is negative, it is
unchanged, as are nonnegative indices 0 and 1. For \(k<0\) we would
have \(d(P)\le1\), and for \(k\ge2\) we have \(d(P)\ge b-3\ge2\).
For \(k=0,1\) use
\[
                    d(P)=2(kL+A-B)+f-e-3k.
\]
The comparison with 2 is preserved, since the parenthesized quantity
either stays fixed or keeps its sign with magnitude at least 7.
Apply the smaller window identities and lift back.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Lemma~\ref{window} and Proposition~\ref{transport} give the periods.
Here are the records for \eqref{fail}, obtained by substitution in \eqref{loc}.
\begin{center}
\begin{tabular}{ccccc}
\toprule
Shift & \((X,Y)\) & Initial indices & Translated indices & Values\\
\midrule
\(w\)&\((b-3,0)\)&\((L+1,L)\)&\((3L+1,L+2)\)&\(1\to3\)\\
\(Q\)&\((b-1,2)\)&\((2L,1)\)&\((4L+2,2L+3)\)&\(2\to3\)\\
\bottomrule
\end{tabular}
\end{center}
Section~\ref{finite} verifies these through \(L=49\). Thereafter all marks
lie in \([0,3]\cup[L-1,L]\). Inserting at 3 gives exactly the formulas
for \(L+2\). Thus the failures occur for every \(m\), at difference 1
and at \(x=p-1\) with difference \(W+1\), respectively.
\end{proof}
\newpage
\section{Finite certificates}\label{finite}
\begin{prop}\label{base}
For every odd \(L\) from 3 to 49 the two window identities and the
four entries in the boundary table hold. In addition, \(\gap_{49}\) holds.
\end{prop}
\begin{proof}[Computer-assisted proof]
For each odd \(L=3,5,\ldots,51\) construct a candidate table for
the square of Section~3. We describe the checks and why a successful
check proves the result. The code in Section~\ref{code} supplies the
certificates and their proofs.

\paragraph{Packing.}
Set \(I=i+10,\ J=j+10\). For a fixed \(I\), store two natural numbers
whose bits at position \(X+D Y+D^2 J\) encode the prescribed value.
The pitch \(D=b\) except that \(D=101\) for \(L=49\), so that the
last two boards align. Extra slots do not extend the offset domain.
A separate mask \(M_I\) tests both physical coordinates for nonnegativity.

\begin{center}
\begin{tabular}{lccccc}
\toprule
Value & 0 & 1 & 2 & 3 & Outside\\
\midrule
First bit & 1 & 0 & 1 & 0 & 0\\
Second bit & 0 & 1 & 1 & 0 & 0\\
Legality & 1 & 1 & 1 & 1 & 0\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Recurrence.}
The previous row, the current row shifted left by \(D^2\) bits and the
previous row shifted likewise give the three options. Let \(H_a\) be the
set of bit positions where some option equals \(a\), for \(a=0,1,2\).
The three tests read directly from the two bits. Neither 3 nor the
outside marker passes any of them. Set
\[
 U=M_I\cap H_0,\qquad V=U\cap H_1,\qquad Z=V\cap H_2 .
\]
The masks for values \(0,1,2,3\) must be \(M_I\setminus U\),
\(U\setminus V\), \(V\setminus Z\), \(Z\), respectively. Check the two
encoded planes against these masks. The illegal lower edges and
induction on \(I+J\) now force every decoded value to be \(F_L\).
This argument also explains why using the current row in its own
check is sound.

\paragraph{Comparisons.}
For \(L\le49\), mask the positions satisfying each window condition
and the translated index bounds. Compare the two planes at the
specified shifts and read the four witness entries separately.
For \(49\to51\), group free cuts by the sides of the four marks.
Given the block numbers, each side assignment fixes the change in
the indices and offsets. Union the masks of cuts giving that assignment
and compare the aligned values. Legality is preserved by Section~4.
The mask proofs cover every admissible cut, including those at block
boundaries and records with negative indices.

The elaborator generates candidate rows. Each batch of Boolean
tests is proved equal to true by reflexivity after kernel reduction.
A concatenation lemma fixes the total range. The resulting three
proofs establish exactly the assertions of the proposition.
\end{proof}

\newpage
\section{Code and formal verification}\label{code}
The Lean 4.19.0 project uses only the Lean distribution. The following
link points to the exact proof revision in the public repository.

\begin{center}
\href{https://github.com/nikat/ai-math-results/tree/eea776dff007a28483fd26908f7313b64b4907a3/results/vector-subtraction}{\texttt{nikat/ai-math-results}\quad\texttt{results/vector-subtraction}}\\[2pt]
\href{https://github.com/nikat/ai-math-results/tree/eea776dff007a28483fd26908f7313b64b4907a3/results/vector-subtraction}{\texttt{\proofid}}
\end{center}

Run \code{lake build}, \code{make check} and \code{make replay} in that
directory, in order. The last command rechecks the proof dependencies
in a fresh environment over Init and Std. The main results use only
the standard axioms \code{propext}, \code{Classical.choice} and
\code{Quot.sound}. No native evaluation axiom or external solver is
needed. The specialization of the reduction in~\cite{C} is proved
locally.

Import \code{GrundyPeriodicity} and \code{GrundyInsertion}.
The names below are relative to the namespace \code{Grundy}. The
natural-coordinate statements quantify over every function satisfying
the two mex conditions on legal moves. No option has the current value,
and every smaller nonnegative value occurs among the options.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Statement & Lean declaration\\
\midrule
Game specification and uniqueness & \code{IsSG}, \code{sg\_isSG}, \code{sg\_unique}\\
Theorem~\ref{main}, both identities & \code{periodicity\_nat}\\
Equation~\eqref{fail} and the two equivalences & \code{sharpness\_nat}, \code{thresholds}\\
Original bounds for the integer recursion & \code{conjecture3\_a2}\\
Lemmas~\ref{strips} and~\ref{window} & \code{reduceD}, \code{global\_window}\\
Theorem~\ref{ins} and the length-six example & \code{insertion}, \code{gap\_six}\\
Window and witness induction steps & \code{transfer}, \code{witness\_step}\\
Proposition~\ref{transport} from the finite inputs & \code{all\_windows}\\
Proposition~\ref{base}, windows and witnesses & \code{Cert.finite\_windows}, \code{Cert.finite\_sharp}\\
Proposition~\ref{base}, insertion base & \code{Cert.checked}\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Scale.}
Summing \(b^2(M+11)^2\) over the 25 sizes gives
\(5\,773\,839\,680\) indexed cells, including outside markers.
The independent script \code{scripts/count.py} reports
\(5\,463\,342\,772\) distinct legal positions, counting games separately.
The counts describe the calculation and are not premises of the proof.

\paragraph{Contributions.}
Nikita Miropolskiy selected the family, checked initial instances and
directed the work. OpenAI ChatGPT and Codex did most of the research
work, including developing the insertion argument, formalizing the
proof, constructing the finite certificates and drafting the manuscript.

\end{document}